\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tabularx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{sea}{HTML}{006760}
\definecolor{ink}{HTML}{193A62}
\definecolor{copper}{HTML}{AF441F}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Eren Ercan},bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\providecommand{\link}[2]{\hyperref[#1]{#2~\ref*{#1}}}
\newcommand{\resulthead}{\par\medskip\noindent{\large\bfseries Results}\par\smallskip}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\rowhead}{\toprule\textbf{Hypothesis}&\textbf{Conclusion}&\textbf{Proof}\\\midrule}

\newcommand{\Nil}{\operatorname{Nil}^{*}}

\newcommand{\sg}{\{+,-\}}
\newcommand{\opp}{\mathrm{op}}

\title[Tensor products of nil algebras]{Which tensor products of nil algebras are nil?}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={Which tensor products of nil algebras are nil?},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
For an infinite field over which $-1$ is a sum of squares, the orders at which the tensor powers of a nil algebra fail to be nil can form any additive subsemigroup of $\{2,3,\ldots\}$, including the empty set. Over a formally real field the set must contain two. Over a finite field of order $q$ it must be closed under adding $q-1$. These conditions suffice. We classify the corresponding sets for countably many algebras and arbitrary opposite factors. Two generators per algebra suffice. Every product on the nil side has all its finite matrices nilpotent after any commutative scalar extension. On the other side it has a faithful simple module over every extension field. A single algebra over $\Q(i)$ with decidable word problem can have $\Sigma^0_2$-complete primitivity for its mixed powers.
\end{abstract}
\maketitle
\tableofcontents
\resulthead
{\small\noindent\begin{tabularx}{\linewidth}{@{}L{.26\linewidth}YL{.16\linewidth}@{}}
\rowhead
One nil algebra & All sets of orders and all finite thresholds, including the field obstruction & \link{one}{Thm.}\\
Several algebras & Prescribed products with both multiplications & \link{many}{Thm.}\\
Several reading speeds & Reduction to diagonal equations in each order & \link{induct}{Prop.}\\
Local algebras & Every prime, every primitive ideal and the radical of each product & \link{units}{Thm.}\\
Decidable word problems & Exact arithmetical complexity, including one fixed algebra & \link{computable}{Thm.}\ and \link{hard}{Cor.}\\
\bottomrule\end{tabularx}}

\section{All tensor orders}
All tensor products are over a field $F$. Algebras are associative and may lack an identity. An algebra is nil if each of its elements is nilpotent. Call $F$ formally real if $-1$ is not a sum of squares, equivalently if $F$ admits an ordering.

\begin{theorem}\label{one}
Let $A$ run through the infinite-dimensional finitely generated nil algebras over $F$. The possible sets
\[
                     S=\{t\ge1:A^{\otimes t}\ \text{is not nil}\}
\]
are precisely the subsets of $\{2,3,\ldots\}$ closed under addition with the following field conditions.
\begin{enumerate}
\item If $F$ is formally real then $2\in S$.
\item If $|F|=q<\infty$ then $t\in S$ implies $t+q-1\in S$.
\end{enumerate}
Each set can be realized by a two-generated graded prime just infinite algebra, with the same answer for all choices of opposite factors. At every order outside $S$, each finite square matrix is nilpotent even after any commutative scalar extension. At every order in $S$ the product is primitive after every field extension.
\end{theorem}

Thus the choice $S=\{m,m+1,\ldots\}$ works for every $m\ge2$ over a non-formally-real field. For $m=3$ both squares $A\otimes A$ and $A\otimes A^{\opp}$ are nil and every mixed cube is primitive. Taking $S=\varnothing$ keeps all finite products nil. Over a formally real field one can take just the even orders, or add all odd orders beginning at any odd integer at least three. Over $\F_2$ a nonempty $S$ is necessarily a final interval.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.72cm,y=.62cm,font=\small]
\foreach \j in {1,...,12}{
 \node[ink] at (\j,3.7){$\j$};
 \foreach \y in {0,1,2,3}\draw[ink!55] (\j,\y) circle(2.6pt);}
\foreach \j in {3,6,9,12}\fill[sea] (\j,3) circle(2.85pt);
\foreach \j in {3,5,6,7,8,9,10,11,12}\fill[sea] (\j,2) circle(2.85pt);
\foreach \j in {3,...,12}\fill[sea] (\j,1) circle(2.85pt);
\foreach \j in {2,...,12}\fill[sea] (\j,0) circle(2.85pt);
\foreach \y/\t in {3/{\mathbb C},2/{\F_3},1/{\F_2},0/{\mathbb R}}\node[left,ink] at (0.45,\y){$\t$};
\end{tikzpicture}
\caption{The least possible set of nonnil orders containing three, shown through order twelve. Over $\C$ only multiples of three are forced. Over $\F_3$ the shift by two adds all odd orders from three on and all even orders from six on. Over $\F_2$ the shift is one. Over $\mathbb R$ the square already forces all even orders.}
\end{figure}
Puczy\l owski \cite{P,Q} proved the ordered-field obstruction and asked about local nilpotence when the tensor square is nil. Smoktunowicz \cite[Theorem 1.1]{Sm} constructed infinite-dimensional affine algebras with both squares nil over every algebraically closed field. Theorem~\ref{one} determines the fields admitting such examples and prescribes all further orders. Corollary~\ref{hard} gives a fixed algebra with computable multiplication for which deciding primitivity from the two counts is complete at the second existential level of the arithmetical hierarchy. The construction of \cite{Two} gives the threshold two with GK dimension two. Here we allow a larger growth bound.

\subsection*{Different factors and opposite multiplication}
Let $I$ be a nonempty finite or countable set. Use a vector $\alpha\in\N^{(I\times\sg)}$ of finite support, with $\N$ including zero. A plus counts copies of $A_i$ and a minus copies of $A_i^{\opp}$. Write $B_\alpha$ for this product, $|\alpha|$ for the number of factors, $\bar\alpha$ for simultaneous reversal of every sign and $e_j$ for a coordinate vector. The empty product is $F$.

\begin{theorem}\label{many}
For infinite-dimensional affine nil algebras $A_i$, the possible sets $\mathcal S$ of $\alpha$ with $B_\alpha$ nonnil are characterized by
\begin{align*}
 &0\in\mathcal S,\quad e_j\notin\mathcal S,\quad
 \mathcal S+\mathcal S\subseteq\mathcal S,\quad\overline{\mathcal S}=\mathcal S,\\
 &2e_j\in\mathcal S &&\text{if $F$ is formally real},\\
 &\alpha+(q-1)e_j\in\mathcal S
 &&\text{if $|F|=q$, $\alpha\in\mathcal S$ and $\alpha_j>0$}.
\end{align*}
One can take each $A_i$ generated by two elements of degree one. After any field extension every nonzero ideal of $A_i$ contains a tail of its grading, and every nonzero ideal of $B_\alpha$ contains a power of $B_\alpha$. All these algebras are prime. For $\alpha\in\mathcal S$ there is a homogeneous nonnilpotent element and the product is primitive over every extension field. For $\alpha\notin\mathcal S$ all finite square matrices over $B_\alpha\otimes D$ are nilpotent for every commutative unital $F$-algebra $D$.

Given any positive function $\omega(n)\to\infty$ the algebras can be chosen with
\[
                  n+1\le \dim (A_i)_n\le C n^{\omega(n)}
\]
and lower GK dimension two. The constant may be taken uniform in $i$.
\end{theorem}

For example, over $\C$ one may prescribe $A^{\otimes t}$ nil for every $t>0$ and $A^{\otimes a}\otimes(A^{\opp})^{\otimes b}$ primitive precisely when $a=b$. One can also prescribe $A\otimes A$ primitive and $A\otimes A^{\opp}$ nil, by taking both counts even. Over $\F_2$ one can specify any collection of subsets of distinct factors closed under enlargement and excluding singletons, by using the support of the vector after forgetting signs. Thus the minimal sets producing a primitive algebra can be any antichain of finite sets of size at least two.

\begin{proof}[Necessity and reduction of Theorem~\ref{one}]
Tensoring two nonnilpotent elements gives a nonnilpotent element, and taking the opposite reverses all signs. Over a formally real field let $x_1,\ldots,x_r$ generate a factor. At every length $n$ some word of length $n$ is nonzero. A linear functional $\lambda$ detecting it gives
\[
           (\lambda\otimes\lambda)\left(\left(\sum_i x_i\otimes x_i\right)^n\right)
                      =\sum_{|w|=n}\lambda(w)^2\ne0 .
\]
Over $\F_q$ write a nonnilpotent element as a sum of pure tensors with scalar weights. Repeat the $j$th chosen factor of each summand $q-1$ more times, keeping its weight once. For each power choose a product of functionals detecting the original power. Repeating the corresponding functional works for the new power since $u^q=u$. This proves necessity. For sufficiency in Theorem~\ref{one} apply Theorem~\ref{many} with one index and membership depending only on the total.
\end{proof}

\paragraph{Plan of the proof.}
A long tensor will contain many copies of a shorter tensor with coefficients chosen to annihilate prescribed matrix products. In several factors the matrices can read different numbers of letters at each multiplication. We place the shorter tensors so that unequal choices of a word, or incompatible directions, force a vanishing at an earlier order. At the new order only equal choices remain. We begin with the resulting equations.

\section{Diagonal equations}\label{diag}
Use a fixed finite set $R$ of variables, called rows, each with a label in $I\times\sg$. For an exponent vector $u$ on $R$ let $\pi u$ add the exponents with the same label. Write $x_j=(x_{rj})_{r\in R}$ for a column, $1\le j\le N$.

\begin{lemma}\label{solve}
Fix $k\ge1$ and finitely many distinct nonempty sets $E\subseteq R$ with $\pi{\bf1}_E\in\mathcal S$. Consider $s$ equations
\begin{equation}\label{low}
           \sum_{j=1}^N a_{ij}x_j^{u_i}=0,\qquad
            |u_i|=k,\qquad \pi u_i\notin\mathcal S .
\end{equation}
Suppose the coefficients lie in a space of dimension $w$ over the prime field. For $N$ sufficiently large, polynomially in $1+s+w$, these equations have a solution over $F$ with every row nonzero and
\begin{equation}\label{high}
                     H_E=\sum_j\prod_{r\in E}x_{rj}\ne0
                         \quad\text{for every specified }E .
\end{equation}
The entries may be taken in a fixed finite-dimensional space over the prime field independent of $s,w,N$ and the coefficients. The list of sets may be empty.
\end{lemma}

\subsection{Positive characteristic}
\begin{proof}[Proof of Lemma~\ref{solve} in characteristic $p>0$]
Choose a nonzero $\F_p$-linear functional $\lambda:F\to\F_p$. We first show that on a fixed finite $\F_p$-subspace $V\subset F$ no nontrivial $\F_p$-linear combination of the functions
\[
                     x\longmapsto \lambda(x^{{\bf1}_E})
\]
on $V^R$ is a sum of functions $L_u(x^u)$, for the permitted exponents in \eqref{low} and arbitrary additive maps $L_u:F\to\F_p$.

To see this, put $G=(F^\times)^R$. Each monomial gives a homomorphism $\theta_u:\F_p[G]\to F$ sending $[g]$ to $g^u$. Its image is a field. Indeed it contains every $u_r$th power for any $u_r>0$, so for nonzero $z$ in the image it contains $z^{u_r-1}(z^{-1})^{u_r}$. In particular the kernels are maximal ideals. For $F\ne\F_2$ distinct squarefree monomials have distinct kernels, by varying one coordinate.

Suppose $F\ne\F_2$ and $\theta_u$ has the kernel of $\theta_{{\bf1}_E}$. The latter map is onto, so $g^u=\sigma(\prod_{r\in E}g_r)$ for a field embedding $\sigma:F\to F$. Varying a single coordinate, over an infinite field each exponent on $E$ equals the same $p^a$, and all others are zero. Indeed $(1+X)^b=1+X^b$ for a positive exponent defining an additive power, forcing $b$ to be a $p$-power by the binomial expansion. Over $\F_q$ the exponents on $E$ are $p^a\bmod(q-1)$ for a common $0\le a<[\F_q:\F_p]$, and those off $E$ are zero modulo $q-1$.

We must also distinguish literal supports, since the finite field condition permits increments only in occupied coordinates. On all of $F^R$ the alternating sum over setting selected coordinates of $E$ to zero, with coordinates outside $E$ held at zero, extracts exactly the terms of support $E$. For this support, kernel equality is impossible for a forbidden $u$. Its label vector would be a sum of $p^a$ copies of $\pi{\bf1}_E$, followed in the finite case by permitted increments. The Chinese remainder theorem therefore gives a finite linear combination of evaluations on $G$ killing all forbidden monomials of that support and taking $x^{{\bf1}_E}$ to a value detected by $\lambda$. Apply the support extraction to these evaluations. For $\F_2$ there is no forbidden monomial of that support and the extraction alone works. The coordinates needed for all these evaluations span a fixed finite space $V$ as claimed. Enlarge it to contain $1$.

Take the columns independently uniform on $V^R$. Expanding \eqref{low} in prime field coordinates gives $O(sw)$ equations of degree at most $k$, since the span of products of $k$ entries of $V$ has bounded dimension. Denote their common zero event by $Z$. Its indicator is the product of $1-f^{p-1}$ over the scalar equations $f=0$. It is one at zero. A polynomial of degree $D$ giving a nonzero function on an $\F_p$-cube is nonzero on at least a $p^{-D}$ fraction of the cube. Reduce each degree below $p$ and use induction on the variables, retaining a nonzero leading coefficient in a variable of positive degree. Hence $\Pr(Z)\ge p^{-O(sw)}$.

Expand the indicator of $Z$ in additive characters of the equations. For every nonzero vector $b$ over $\F_p$ the absolute value of
\[
            \mathbb E\,{\bf1}_Z
             \exp\left(2\pi i\sum_E b_E\lambda(H_E)/p\right)
\]
is at most $\rho^N$ for some fixed $\rho<1$. Each term in the normalized character average factors over columns. Its phase on one column is nonconstant by the assertion just proved, and the column set is fixed and finite. Fourier inversion gives positive probability for $Z$ together with all $\lambda(H_E)=1$ once $N$ is large enough. The probability of even one zero row is at most $|R|p^{-N}$, which can be subtracted as well.
\end{proof}

\subsection{Characteristic zero}
We record the arithmetic input. For fixed $k\ge2$, a system of $l$ rational forms of degree $k$ has Zariski dense rational zeros if its Birch rank is larger than a polynomial in $l$ and it has a smooth real zero. Here the rank is the codimension over the algebraic closure of the locus of dependent gradients. Indeed high rank gives a geometrically integral complete intersection. Lampert, Snowden and Ziegler \cite[Proposition 4.1 and proof of Corollary 4.6]{LSZ} obtain smooth points at all finite places with polynomial bounds, uniformly in the prime. The argument works over any fixed number field, assuming smooth points at all real places.

Here is a way to apply the smooth projective version of Skinner's theorem \cite[Corollary 1]{Skin}. Choose a vector dimension $m$, polynomial in $l$, so large that $m-l+1$ exceeds both the finite-place bound and $l(l+1)(k-1)2^{k-1}$. Require the original Birch rank to exceed $m+l$. A general $m$-plane cuts the projective zero set smoothly, by Bertini and avoidance of the singular locus. The restricted Birch rank is at least $m-l+1$. Indeed for each projective linear combination of the equations the corresponding hypersurface has singular cone of codimension at least the original rank. A general $m$-plane cuts that hypersurface smoothly. In the incidence of a combination, a plane and a projective singular point of its restriction, the fibre over a fixed combination has dimension at most the dimension of the Grassmannian minus one. To see the dimension bound including the point, at a smooth point of the hypersurface the plane must contain it and lie in its tangent hyperplane, costing $(n-m)+(m-1)$ conditions in $n$ variables. The point varies in dimension $n-2$. At a singular point containment alone suffices for the bound. Allowing $l-1$ parameters and returning to affine cones proves the asserted estimate. At each archimedean place choose a plane through a smooth point transverse there. Small moves of the plane keep a nearby solution. Approximation on a Grassmannian chart thus gives a general rational plane with these local properties. The finite-place bound applies to its restrictions, so Skinner gives rational points arbitrarily near the prescribed smooth projective points. Scaling yields affine Zariski density. For the corrected treatment of the singular integral see Frei and Madritsch \cite[Section 6]{FM}.

\begin{proof}[Proof of Lemma~\ref{solve} in characteristic zero]
If $F$ is formally real take $V=\Q$. Otherwise let $V$ be the rational span of $1,\xi_2,\ldots,\xi_r$ with $1+\sum_{i>1}\xi_i^2=0$. Write each entry in a basis of $V$. Split the coefficients $a_{ij}$ in a rational basis first, imposing each component equation separately, then split the products in a basis of $V^k$, the span of $k$-fold products. This gives $l=O(sw)$ rational forms in disjoint groups of variables $X_j$, one group per column. Each form is a sum of polynomials on individual groups.

We may discard polynomially many columns so that every nonzero linear combination of the remaining independent equations uses at least $T$ groups, where $T$ is any prescribed polynomial in $1+l$. If a combination uses fewer, set its groups to zero, lose at least one equation, and repeat. This costs at most $lT$ columns. A dependence off a fixed set of groups can always be taken rational, so the support assertion holds over the algebraic closure. For $k=1$ the remaining equations are independent linear forms. For $k>1$ the Birch rank is at least $T-l+1$. For each fixed projective combination, vanishing of its gradient imposes a separate proper condition in each of at least $T$ groups. Allowing the combination to vary costs at most $l-1$ dimensions.

Write $P_j$ for the vector of contributions from one group, in the $l'$ remaining independent equations. The positive cone of its real values is its linear span. In the formally real case each exponent vector has an odd entry, since all sums of doubled coordinate vectors are allowed. Independent sign changes thus average every component to zero. Otherwise let $\eta$ vary in $V\otimes_\Q\mathbb R$ by taking a uniformly distributed unit vector in $\mathbb R^r$ and mapping its coordinates to the given spanning list. Evaluate a group at entries $c_r\eta$ for arbitrary real constants $c_r$. The average of $\eta^k$ is zero. For even $k$ it is a constant times $(1+\sum_{i>1}\xi_i^2)^{k/2}$, by the spherical moment formula in the commutative graded algebra of powers of $V$. Every linear functional nonnegative on the image therefore vanishes at these entries, by continuity. Pure powers span $V^k$ by polarization, so the functional vanishes identically on the image. Separation in its span proves the cone assertion.

Here is the smooth point argument. Choose at most $l'$ groups with one value in each giving a basis, using the support bound to avoid used groups. From fresh groups choose $l'$ disjoint further families of at most $l'$ groups each, each family spanning the target. Their value sets each generate the entire target as a positive cone. Any vector, in particular the negative sum of the first basis, is a sum of nonnegative multiples of at most one value from each family. To verify this, retain finite positive spanning subsets and minimize distance to the vector over the finitely many cones obtained by picking one ray per family. A nonzero residual is orthogonal to the positively used rays. The nearest point can then be represented by at most $l'-1$ such rays. An unused family has a ray with positive inner product with the residual, improving the distance. This proves the assertion. Absorb the multipliers by taking real $k$th roots. The resulting zero is smooth by radial differentiation in the first basis groups. It suffices to have $T>l+l^2$ here.

For large enough $T$ rational zeros are now Zariski dense. Each desired $H_E$ is nonzero on this variety after scalar extension. Indeed adjoining $H_E$ gives one more independent condition. Every combination involving it has a nonconstant contribution on every retained group, since its row multidegree differs from those of the equations. Even when the degrees differ, the same gradient argument gives codimension at least $T-l$ for dependence. This forces the joint zero set to have codimension $l'+1$, since a larger component would lie in the dependence locus. The same argument applies to $\sum_j x_{rj}^{k+1}$ for each row. The original variety is geometrically integral, so all the required open conditions hold at once at some rational point. Density persists for open conditions over $F$ by splitting any finite list of coefficients over $\Q$. This proves the lemma.
\end{proof}

\section{Reading several words at different speeds}\label{cuts}
Fix a stage $h\ge1$ and any fixed finite list of algebra indices, called active. We use binary tensors, concatenating by tensor product. A slot is one of a fixed finite list of tensors of length $L$ in letters for a given algebra. Each has a type $U,V$ or $C$, a colour $c$ in a finite set and a sign $\sigma$. Slots of distinct labels have disjoint supports. Opposite multiplication reads a tensor from the other end, including the letters within a slot. The sign on a slot is a separate part of its label.

Use $1\le t\le h$ tracks, each with an active algebra index and a reading direction $o\in\sg$. A step reads between one and $h$ letters on each track. Assign an independent generic $h$ by $h$ matrix to each tuple of binary words read in one step, with commuting entry variables. For fixed strings on the tracks let the matrix of $r$ steps be the sum over all paths reading exactly the strings in $r$ steps, multiplying the step matrices in time order. Pair this matrix multilinearly with tensors on the tracks. This pairing will test the powers of an arbitrary matrix whose entries are linear combinations of products of nonempty words, one word in each factor.

A test $T$ is a linear combination of strings of slots of the same length. It will always stand as a separate tensor factor. Put
\[
       g(a)=(h+1)(a+1),\quad M(a)=4h g(a),\quad
       R(a)=10M(a)
\]
for a test of length $a$ in letters. A background is a concatenation of runs of identical ordinary slots, allowing partial slots with arbitrary exterior contractions at the ends. Fix a bound $J$ on the number of runs per background. Write $Z(\beta,T)$ for the following condition on a family of tests, all of length $a$. On a nonempty subset of the tracks place one complete test each, with the indices and reading directions on this subset counted by $\beta$. Any colour and either slot sign may be used, independently. Place backgrounds before and after each test and on the remaining tracks. If each total length is at most $M(a)$, every matrix of $r$ steps pairs to zero. A track without a test may also have length zero. This condition includes every $t\le h$ and every ambient list of active indices and reading directions.

\begin{lemma}\label{cut}
Consider a pairing with many separate tests of length $a$, with successive tests on each track separated by more than $10R(a)$ letters. Assume every test is at least $10R(a)$ letters from the two ends of its track. Between tests allow backgrounds for which each test-free subinterval of length at most $M(a)$ has at most $J$ runs. Interpolate each path linearly in time and mark the times it passes the centres of the tests. Group consecutive marked times if their gap is at most $R(a)$, taking transitive closure. Suppose that for every path some group has vector $\gamma\notin\mathcal S$, and that $Z(\beta,T)$ holds for all $\beta\notin\mathcal S$ with $|\beta|\le|\gamma|$ for that group. Then the pairing is zero.
\end{lemma}
\begin{proof}
Divide time into full intervals of $g(a)$ steps and a final remainder. In each full interval starting at $u$ use candidate cuts at $u+j(a+1)$ for $0\le j\le h$. At most one test per track is met there. At most one candidate per track is strictly inside a test, since the speed is at least one. Thus each path has a simultaneous clean cut in every full interval.

To sum over paths we must preserve all cancellations between two cuts. In each interval insert the identity
\[
        1=\sum_{\varnothing\ne D\subseteq\{\text{candidates}\}}
                  (-1)^{|D|+1}{\bf1}_{\{\text{all cuts in }D\text{ are clean}\}} .
\]
In each term fix the positions on all tracks at all selected cuts, including the initial and terminal positions. Omit infeasible choices. Between consecutive cuts the sum is unrestricted, and each track reads at most $M(a)$ letters. No test is cut. At a cut through an ordinary slot expand that slot into a sum of left and right factors by coordinate contraction. The resulting matrix is a product of independent segment matrices.

Choose any path through the specified positions. No segment can contain centres from different groups. In the indicated group the vector is a sum of the vectors of its segments, so one segment has vector outside $\mathcal S$. That segment contains at most one test on each track. It vanishes by the assumed condition. The proof uses only clean positions as restrictions on paths, even though the group was located on one path.
\end{proof}

The same cut argument works when incomplete tests meet the two ends of the full strings, or when exterior contractions there are prescribed. Use candidate times only in full intervals away from the ends, and apply the argument to a group far enough inside that the segments containing its tests have both cuts in the interior. In this use the other segments, even if long, need no vanishing property.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.92cm,y=.77cm,font=\small]
\foreach \y/\u/\v/\d in {2/2.1/3.3/1,1/3.1/4.6/2,0/8.8/9.9/3}{
\draw[ink,thick] (0,\y)--(14,\y);
\node[left,ink] at (0,\y){$\d$};
\fill[sea!25] (\u,\y-.16) rectangle (\v,\y+.16);
\draw[sea,line width=1.3pt] (\u,\y)--(\v,\y);}
\foreach \x in {1,5.7,8.15,12.4}{\draw[copper,dashed,thick] (\x,-.44)--(\x,2.44);}
\draw[<->,ink] (1,2.7)--node[above]{two complete tests}(5.7,2.7);
\draw[<->,ink] (8.15,2.7)--node[above]{one test}(12.4,2.7);
\node[below] at (7,-.55){time along one path};
\end{tikzpicture}
\caption{Clean cuts leave each shaded test whole. When a forbidden vector splits between segments, at least one segment is forbidden. Inclusion and exclusion lets every path between fixed cut positions contribute.}
\end{figure}

\section{Separating the word choices}\label{code}
In passing from orders below $k$ to order $k$ we need many different strings built out of the previous tests. The following placement argument uses only the speed bounds. Each marked interval will hold one previous test of length $a$, with $a$ a multiple of $L$. All other positions are filled with one repeated slot. Positions are specified in multiples of $L$.

\begin{lemma}\label{separate}
Given $N\ge2$, there are $N$ patterns of equal length at most
\[
                        C_h a(1+\log N)^{C_h},
\]
each with the same positive number of marked intervals, and also their reflections. Here the length $a$ is even in slots. The intervals have gaps and end margins greater than $10R(a)$. Use any $k\le h$ copies with arbitrary starting times and speeds in $[1,h]$. The identifier of a copy is its pattern index together with whether it is reflected in the direction of reading. Group the marked times as in Lemma~\ref{cut}. Each group uses at most one mark from each copy. For any assignment of signed algebra indices whose total vector is forbidden, the following hold.
\begin{enumerate}
\item Some group has forbidden vector.
\item If the identifiers are not all equal, some group has forbidden vector of size strictly less than $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $B=4h^2+4$. A node consists of children of common radius $b$, placed about its centre at offsets
\[
                    \pm D_i,\qquad D_i=Q^i b,\quad 1\le i\le m,
                    \qquad Q=1000(h+1)^3 .
\]
Its radius is $2D_m$. Take the smallest $b$ to be a multiple of $L$ between $20R(a)$ and $22R(a)$. At the bottom a child can be empty or have a single mark centred in it, using a common even slot length for the tests. All test lengths below can be chosen even in slots. The number $m$ of scales at each node is bounded in terms of $h$ alone.

We justify the separation used at every node. Except for at most $B$ indices $i$, no mark in the positive child $i$ of any copy is grouped with a mark outside the positive children $i$ of the copies. The same assertion holds on the negative side. To see this, let $\tau_p$ denote the centre time of copy $p$. Exclude indices with
\[
                D_i/(10h)\le|\tau_p-\tau_q|\le 10D_i
\]
for any pair. This costs at most one per pair. For nearer centres, the time bands of distinct signed children cannot approach within $R(a)$, by the speed bounds and the scale ratio. For centres farther apart, any child of $q$ approaching a child $\pm i$ of $p$ within $R(a)$ must have offset magnitude between $|\tau_p-\tau_q|/2$ and $2h|\tau_p-\tau_q|$ and lie on the side toward $p$. There is at most one such signed child for this ordered pair, independent of $i$. Its centre time must be at distance between $D_i/(2h)$ and $2D_i$ from $\tau_p$, costing at most one more index. These estimates use that the time radius of a child is at most $b$. With these exclusions no edge joining times at distance at most $R(a)$ leaves the specified collection. Also a group cannot repeat a track. The first $k+1$ marks of such a group would have time span at most $kR(a)$, smaller than the same-track separation by the choice of $Q$.

At the bottom use two symbols. On both sides reserve $B+1$ scales with a mark always present. On the positive side reserve four disjoint lists of $B+1$ further scales, one per pair (symbol, direction). To implement this with reflection, use the list for (symbol, forward) on the positive side and that for (symbol, backward) on the negative side. Use no other marks. An unexcluded common scale proves part 1 since its groups sum to the total vector. If identifiers differ, partition the copies by identifier. One part has forbidden vector by addition closure. An unexcluded scale for this part isolates just its marks, proving part 2.

For the next alphabet, encode each new symbol as a string of $m$ old symbols differing from each other string in more than $B$ places. Place the same string on the two sides in order of increasing distance. A reflection passes the direction to each child. At every unexcluded positive scale the induction hypothesis applies to the entire list of children. For part 2 choose a scale where the identifiers still differ. If directions differ every scale works. Otherwise use the distance of the code. The induction is legitimate because the selected children have no group meeting their exterior.

For clarity, one can encode every pair of old symbols by repeating the first $B+1$ times and then the second $B+1$ times. This squares the alphabet at each step, preserving the equal mark counts. Thus $O(1+\log\log N)$ steps suffice, multiplying length each time by a constant depending only on $h$. Distinct patterns in a fixed direction have different marked positions.
\end{proof}

\section{Constructing the tests}\label{tests}
Use colours in the group $G_h=(\Z/2)^h$ at stage $h$. A row is $(i,c,\sigma)$, labelled by $(i,\sigma)$, with $i$ active and $c\in G_h$. On this row use just its two slots $U,V$. We describe the test in the order of its slots, without reversing letters inside a slot. Write a plus row in its given order and a minus row in reverse slot order when comparing the rows. In this convention the coefficient arrays are all indexed by the same set of strings in the symbols $U,V$, allowing zero coefficients.

\begin{proposition}\label{induct}
At each stage there are nonzero tests $T_{i,c,\sigma}$ of the same even length in slots with these properties.
\begin{enumerate}
\item $Z(\beta,T)$ holds for every forbidden vector $\beta$ on the active indices with $1\le|\beta|\le h$.
\item Every string in the common indexing set has the same counts of $U$ and $V$, both positive.
\item For any subset $E$ of rows with distinct colours, of size at most $h$, whose labels give an allowed vector, the sum over strings of the product of the coefficients in these rows is nonzero in the comparison convention above.
\end{enumerate}
For fixed stage data the test length in slots and the maximum rank at a cut are polynomially bounded in $L$, provided the slot coefficients are products of $O_h(L)$ elements from fixed finite-dimensional prime field spaces and the ranks at all cuts of the slots are at most $L$.
\end{proposition}

\begin{proof}
Build the tests for orders $k=1,\ldots,h$, keeping parts 2 and 3 throughout. For $k=1$ take $N$ distinct strings of $2\lceil\log_2 N\rceil$ slots formed by concatenating $UV$ or $VU$ independently. Use their reversed strings on minus rows. Give string $j$ on row $r$ coefficient $x_{rj}$.

For $k>1$, use Lemma~\ref{separate} with the preceding tests. On a plus row use pattern $j$ and on a minus row its reflection. Fill every mark by the preceding test of that row, without changing it. Use $U$ elsewhere. Write $W_{rj}$ for this tensor and form
\[
                             T_r=\sum_{j=1}^N x_{rj} W_{rj}.
\]
There are equal counts in every term, and the marks can be recovered on a supported string. Indeed all potential bottom mark positions are fixed disjoint intervals, and each occupied interval contains a $V$. Thus the different choices of $j$ have disjoint supports within a row. After reading the minus rows backwards in slots, the positions for a given $j$ agree across rows. If there are $m$ marks, the sum required in part 3 is the $m$th power of the preceding sum times $H_E$ of \eqref{high}. At $k=1$ it is simply $H_E$.

Consider the equations for $Z(\beta,T)$ with $|\beta|\le k$. Expand in the choices of $j$ on the tested tracks. For $k>1$ the identifier in the direction of reading is $(j,o\sigma)$, where we multiply signs. When $|\beta|<k$ and $\beta$ is forbidden every expansion vanishes by Lemmas~\ref{separate} and \ref{cut}. The same holds at $|\beta|=k$ for unequal identifiers, using part 2 of Lemma~\ref{separate}. Inside a pattern the earlier tests have large end margins, so a short segment containing one of them has only repeated filler around it on that track. On another track a short segment can cross the join to an exterior background. To allow this join without increasing the number of runs indefinitely, impose the conditions with bound $J+2(h-k)$ at order $k$. Each preceding step then permits both extra joins. A segment crossing both joins contains the whole pattern and hence cannot be short.

For equal identifiers the vector of row labels is $\beta$ or $\bar\beta$. Both are forbidden. Thus every remaining equation has the form \eqref{low}, also at $k=1$. We impose it separately on every entry and every monomial in the commuting matrix variables.

Here are the size estimates that allow Lemma~\ref{solve} to be applied. With length $a$ in letters there are polynomially many choices in $1+a$ of segment lengths, step counts, placements and backgrounds of boundedly many runs. For an end inside a slot it suffices to use coordinate contractions forming a basis at that cut. If the entire background lies within one slot the product of the two cut ranks bounds the number needed. The number of matrix variables is fixed at this stage and the degree is at most $M(a)$. Hence the number of scalar equations is polynomial in $1+a+L$ under the rank hypothesis, or polynomial in $1+a$ with the previous slots fixed.

Every coefficient is a sum of products of at most polynomially many earlier entries. Products of at most $D$ elements drawn from a space of dimension $b$ span a space of dimension at most $\binom{D+b}{b}$, by expanding in a basis. We use coordinate contractions, so this bound applies without inversions. Lemma~\ref{solve} allows a fixed space of new entries at each step. For fixed $h$ there are just $h$ steps. The new length $a$ is bounded by the previous length times a polynomial in $1+\log N$. Thus the required lower bound on $N$ is polynomial in the previous data and $1+\log N$, and can be met with $N$ polynomial in $1+L$ under the hypotheses in the statement.

To bound cut ranks, keep all the complete marks as separate tensor factors. At a cut through a pattern at most one mark is cut. The cut rank is bounded by the preceding maximum cut rank times $N$, and the number of possible intervals with contractions is bounded by the square of the length times the square of this rank. These are the polynomial bounds needed below.
\end{proof}

\section{One algebra for each index}\label{build}
At level $h=1$ take distinct binary words of equal length for the labels $(A,c,\sigma)$, $A=U,V,C$, $c\in G_1$. Start a word with $1110$ and then write a distinct four-bit string, putting a zero after each bit. These words have recognizable boundaries. Write $L_h=L$ for the common length at level $h$. At stage $h$ activate the first $h$ indices, or all if fewer. Unused indices copy the first algebra until activated.

Fix a label $(c,\sigma)$ and list the elements $(u,\tau)$ of $G_h\times\sg$ in a fixed order beginning with $(0,+)$. In the following display the product is in that order, and $U,V$ without subscripts have label $(c,\sigma)$. For $\delta=0,1$ put $D_0=U,D_1=V$, and set
\[
 P=\left(\prod_{(u,\tau)}
 C_{c+u,\sigma\tau}U_{c+u,\sigma\tau}
 V_{c+u,\sigma\tau}U_{c+u,\sigma\tau}\right)D_\delta U .
\]
For the last placement we need to distinguish different occurrences of a test. Choose
\[
   H=1000(h+1)^3,\qquad m=H^{h^2+10}.
\]
In Proposition~\ref{induct} give each active index $i$ temporary copies $(i,j)$, $1\le j\le m$. A vector on these indices is allowed precisely when its restriction to each $j$, viewed on the original indices, is allowed. These conditions again satisfy Theorem~\ref{many}'s closure rules. All copies use the same old slots. Use $J=10|P|+20$, where $|P|$ counts slots. The next slot of type $A$ with colour $(c,\delta)$ and sign $\sigma$ is
\begin{equation}\label{rec}
                 P\,(U^b T_1)\cdots(U^b T_m)\,U^b A_{c,\sigma} U^b\,(T_m U^b)\cdots(T_1 U^b)\,\check P .
\end{equation}
The check reverses the order of slots. Both copies of $T_j=T_{(i,j),c,\sigma}$ have the same order. Choose $b$ arbitrarily large after constructing the tests, in particular $bL>100(R(a)+|P|L)$ for the physical test length $a$. Denote the new length by $L_{h+1}$. Nonzero terms have unique lower slot strings. The first slot identifies $(c,\sigma)$, the tag identifies $\delta$, and the middle identifies $A$. This preserves nonempty disjoint supports. The test expansions also have unique choices on a supported string, by their marked positions. Consequently a coefficient at any fixed level is a product of elements from the preceding finite-dimensional spaces, with at most one coefficient per test occurrence at each step. The total number of factors is at most $h^2 L_h$ at level $h$.

For index $i$ let $G_{i,n}$ be the span of the contiguous length-$n$ factors of all its level tensors, with arbitrary contractions on both exteriors. Define
\[
              A_i=T_+((F^2)^*)\big/\bigoplus_{n\ge1}G_{i,n}^\perp .
\]
The relations form an ideal by further contraction. Both generators survive, the algebra is infinite dimensional, and its degree-$n$ dimension equals $\dim G_{i,n}$.

\begin{proposition}\label{nil}
Every forbidden product has all finite square matrices nilpotent after arbitrary commutative scalar extension.
\end{proposition}
\begin{proof}
Choose $h$ covering all indices, tracks, matrix size and word lengths of the matrix in question. Embed smaller matrices by zero padding. The entries are linear combinations of tuples of nonempty words, so the generic matrices of Section~\ref{cuts} specialize to their coefficients. In an opposite factor reverse the letters of the input word in specifying this specialization. In each multidegree the pairing of the $r$th power with a tensor of defining factors is the path sum of that section.

For large $r$ each track reads at least $r$ letters. Expand the higher-level defining tensors down to concatenations of level $h+1$ slots. In the interior of each track these have $2m$ whole tests per slot, at mutual distances greater than $10R(a)$. Every test-free interval of length at most $M(a)$ has the required background bound, by \eqref{rec}. Use the clean cuts of Lemma~\ref{cut} away from the ends.

It remains to show that the counts cannot be accounted for by allowed vectors on every short segment. With just one repeated mark the tracks could take turns in pairs. The indices $j$ in \eqref{rec} prevent this.

Fix the cut positions of one term and any path through them. Put $D=L_{h+1}/2$ and $B=bL$. On each track record the distance to the nearer boundary of a level $h+1$ slot. This coordinate ranges from $0$ to $D$, with slope in absolute value between $1$ and $h$ away from the turns. In this coordinate the centres of $T_j$ are the same on all tracks, separated by $B+a$ and with end gaps at most $2B$. Choose a time $t_0$ in an interval of length $D$ about $r/2$ at time distance greater than $D/H$ from every turn on every track. This is possible since in the enlarged interval each track has at most $2h+2$ turns, and $2h(2h+2)<H$. We may take $r>100D$. Denote the coordinates at this time by $z_p$.

Among $\delta=H^i B$, $1\le i\le h^2+1$, choose one with no pairwise distance $|z_p-z_q|$ in $[\delta,H\delta]$. We have $D>100H^2\delta$. Join tracks at distance less than $\delta$. Each resulting class has diameter at most $h\delta$, and some class has forbidden vector. Choose a representative coordinate $z$ in this class. Toward the more distant endpoint choose a test centre $z_*$ at distance between $5h\delta$ and $6h\delta$ from $z$. It has an index $j_*$.

Every track in the class crosses $z_*$ exactly once within $7h\delta$ of $t_0$, looking both forwards and backwards in time, since there is no turn even within $10h\delta$. No other track can cross it in this larger interval, by the upper speed bound. Collect the clean segments containing these crossings. Each has length at most $M(a)$ in letters per track. Their counts at $j_*$ therefore add to the forbidden class vector. Some segment is forbidden at that index, regardless of its counts at all other indices. It pairs to zero by Proposition~\ref{induct}, assigning to each tested track its temporary index and choosing arbitrary temporary indices on the untested tracks. As in Lemma~\ref{cut} this kills the whole fixed-position sum. The argument works for every choice of defining factors, so the required matrix power is zero.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.89cm,y=.72cm,font=\small]
\fill[sea!8] (1.8,-.1) rectangle (10.8,4.2);
\draw[->,ink] (0,0)--(14.5,0) node[right]{time};
\draw[->,ink] (0,0)--(0,4.6) node[above]{$z$};
\draw[ink,densely dashed] (6.3,0)--(6.3,4.2);
\node[below] at (6.3,0){$t_0$};
\draw[copper,thick] (0,3.2)--(14.4,3.2) node[right]{$z_*$};
\draw[sea,thick] (2,3.84)--(10.6,.40);
\draw[sea,thick] (2,.2)--(10.6,3.64);
\draw[sea,thick] (2,3.58)--(10.6,.57);
\foreach \x in {3.6,9.5,3.086}{\fill[copper] (\x,3.2) circle (2.3pt);}
\draw[ink,thick] (2,5.1)--(10.6,4.32);
\node[ink,right] at (10.7,4.4){another class};
\end{tikzpicture}
\caption{The vertical coordinate is distance to the nearer boundary. On a time interval without turns, a chosen label is crossed once by each member of the selected class. The crossings need not be simultaneous.}
\end{figure}

\begin{proposition}\label{witness}
Every nonempty allowed list has a homogeneous nonnilpotent element in its product.
\end{proposition}
\begin{proof}
Start at a level $h$ large enough for the list, with all indices active. Choose distinct offsets $d_p\in G_h$ for the tracks $p$. At this and all subsequent levels, translate a label $(A,c,\sigma)$ on track $p$ to
\[
                            (A,c+d_p,o_p\sigma)
\]
where $o_p$ is the reading direction, and pad the offsets by zeros at each new level. At level $h$ choose, for each track and label, a dual monomial scaled to pair to one with the corresponding slot and zero with all others. This is possible by disjoint supports. Form $D_0$ by summing over labels the products in separate tensor factors of the chosen functionals for their translations.

For any level $l\ge h$, the power $D_0^{L_l/L_h}$ pairs nontrivially with a tuple of level $l$ slots precisely when the labels are translates of a single label as above. This holds by definition at $h$. In the passage up a level each opposite track compares whole lower slots in reverse order, leaving the pairing within each lower slot to the induction hypothesis. The first slot of $P$, its tag and the middle slot force the stated new labels. For matched labels the fixed strings in \eqref{rec} pair by induction, since translation commutes with the list in $P$ and reversal interchanges the two ends. On comparing copies of $T_j$, the labels have distinct colours, and the row signs are either all the reading directions or all their reversals. Their vector at $j$ is allowed. Equality of the lower symbol strings in reading order is necessary, and the product of lower pairing values is independent of that string by the fixed counts of $U,V$. What remains is the nonzero sum in Proposition~\ref{induct}, possibly with all strings read backwards. The separate tests give a product of such values. This proves the claim at $l+1$, and the arbitrarily high nonzero powers prove the proposition.
\end{proof}

\section{Ideals and growth}\label{finish}
\begin{proof}[Completion of Theorem~\ref{many}]
We give the ideal argument to explain the need for the separate copies in $P$. Scalar extension commutes with the factor spaces in each degree. A sufficiently long supported string determines its alignment at any fixed level. This follows first from the binary marker and then because two consecutive $C$ slots occur precisely at boundaries in \eqref{rec}. Once the previous level is aligned, trim the ends and use the disjoint supports to read its complete slots.

A nonzero homogeneous element $f$ of $A_i$ over any extension field contracts nontrivially inside some level tensor. Every next slot contains that tensor separately in $P$. In a sufficiently long interval leave an initial part untouched to determine alignment, and use a whole next slot farther inside. Its last $C$ identifies $(c,\sigma)$, and the untouched tag in the reflected prefix identifies $\delta$. Within each such group of factors the copy in $P$ is a common separate tensor. Contracting $f$ in this copy is injective on that subspace because it replaces a fixed factor by a nonzero one. The groups are distinguished by untouched coordinates. Hence a linear combination annihilating every multiple of $f$ must vanish, by applying the contractions separately for each group. Duality shows that the ideal generated by $f$ contains a tail. The highest components of any nonzero ideal form a nonzero homogeneous ideal, so the original quotient has finite dimension. By Proposition~\ref{nil} it is nil, hence nilpotent. Thus every nonzero ideal contains a tail, and the product of two tails contains a tail. This proves primeness and just infiniteness.

\end{proof}

Here is the pure tensor argument of \cite[Lemmas 5 and 6]{Two}, allowing different factors. We include a scalar descent argument so the proof works over small fields. A prime algebra has zero left and right annihilators. It also satisfies $uAv\ne0$ for nonzero $u,v$, by multiplying ideals.

\begin{lemma}\label{tp:dep}
Let $K$ be algebraically closed. Suppose $S$ is prime over $K$ and every nonzero ideal of $S_{K(t)}$ meets $S$ nontrivially. If $a,b\in S$, $a\ne0$, and $arb=bra$ for every $r\in S$, then $b\in K a$.
\end{lemma}
\begin{proof}
On $I=SaS$ the rule $T(\sum u a v)=\sum u b v$ is well-defined, since any relation on the left gives an element on the right annihilating $Sa$. The map is a bimodule homomorphism. In the extended ideal $S_{K(t)}(a-tb)S_{K(t)}$ take $0\ne y\in S$. Thus
\[
                           y=w(t)-tT(w(t)),\qquad w(t)\in I_{K(t)}.
\]
Expand at zero. No pole is possible by the lowest term. All coefficients lie in one finite-dimensional subspace of $I$, and they are $y,T(y),T^2(y),\ldots$. Their span is invariant.

Take an eigenvector $z$ of $T$ in the indicated span. Then $T-\alpha$ vanishes on the nonzero ideal generated by $z$ for some scalar $\alpha$. It vanishes throughout $I$ by multiplying by that ideal. Hence $S(b-\alpha a)S=0$ and $b=\alpha a$.
\end{proof}

\begin{lemma}\label{tp:pure}
Every nonzero two-sided ideal in a tensor product of any finite number of the factors $A_i,A_i^{\mathrm{op}},A_i^+,(A_i^+)^{\mathrm{op}}$ contains a nonzero pure tensor, over every field extension.
\end{lemma}
\begin{proof}
Over any extension field the hypotheses for the preceding argument hold at each factor, including after algebraic closure. For the positive factors this follows from the tail property. For the unitizations, the positive part is an essential ideal by the lowest-degree term of multiplication, and the unitization is prime. The tail property then gives intersection with the original factor after adjoining $t$.

Write the product as $S\otimes B$ with $S$ one factor. The remaining product $B$ has zero two-sided annihilation in the sense that $BvB=0$ implies $v=0$. Indeed left and right multiplication on each individual factor, followed by arbitrary functionals, separates points, and tensoring these families separates every finite-dimensional tensor subspace. Choose an ideal element $\sum_{j=1}^m a_j\otimes b_j$ of least positive tensor rank across this cut. Both lists are independent. For $u,v,r\in S$ and $s,t\in B$ multiply on the two sides and subtract to get
\[
              \sum_j u(a_1 r a_j-a_j r a_1)v\otimes s b_j t .
\]
This belongs to the ideal and its first summand vanishes. Minimality makes the whole sum zero. Vary $s,t$ and use separation, then independence of the $b_j$ and primeness of $S$, to obtain $a_1 r a_j=a_j r a_1$ for every $j,r$. The identities persist over the algebraic closure. Lemma~\ref{tp:dep} gives dependence there, and linear independence is preserved under field extension. Thus $m=1$. With the first factor fixed at $u a_1 v\ne0$ the allowable second factors include $B b_1 B$ by multiplication. Induct on the number of factors.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{many}]
Apply Lemma~\ref{tp:pure} to a nonzero ideal.
In a product of either positive factors or their unitizations, multiplying this tensor on both sides by positive factors shows that every nonzero ideal contains $B_\alpha^n$ for some $n$. This proves primeness. For allowed $\alpha\ne0$ the element of Proposition~\ref{witness} lies outside the Jacobson radical of the product of unitizations, since the geometric series for its quasi-inverse has infinitely many nonzero homogeneous terms. Choose a simple module detecting it. Its annihilator is zero by the power property and primeness of the kernel. Restriction to $B_\alpha$ remains simple and faithful.

We finish by detailing the growth choice. Put $L=L_h$, $L'=L_{h+1}$. The maximum cut rank of the new slots is bounded by a polynomial in $L$ depending only on $h$ and $F$, as soon as the old cut ranks are at most $L$. Indeed the only variable positions in \eqref{rec} are separate tests, and a cut splits at most one. The estimates of Proposition~\ref{induct} are uniform because one can fix the finite-dimensional spaces for all stages in advance, using the finite lists of possible rows at each stage. Take $b$ large enough that the new maximum rank is at most $L'$.

For $L\le n<L'$ each factor is obtained in one or two consecutive new slots, allowing contraction of the rest. At $n=L$ include the old slots as well. For any fixed pair of new types there are $O_h(n+1+a+|P|L)$ relevant starts, independently of $b$. Indeed starts meeting a test, a prefix, a middle slot or the join are counted by the lengths of these regions plus $n$ per region. Else only the offset modulo $L$ in a repeated run matters. For each start the product of the two cut ranks bounds the contraction dimension. Consequently
\[
                         \dim(A_i)_n\le C_h n L^{C_h}.
\]
The constants can be fixed before choosing $L_h$ by padding the preceding step. Take $L_h$ large enough to absorb this bound in $n^{\omega(n)}$ throughout that range, apart from the initial finite range. By taking $L'$ still larger the bound summed through $L'-1$ is at most $(L'-1)^{2+1/h}$, including the preceding finite sum.

For the lower bound choose normal monomials by lexicographic elimination. They are closed under contiguous factors and occur at arbitrary lengths, hence admit an infinite word of normal prefixes. Its factor counts strictly increase, since equality of successive counts implies unique right continuation and then eventual periodicity. Arbitrary powers of a word would contradict nilpotence. This proves the lower bound and the assertion on lower GK dimension.
\end{proof}

\section{Products of local algebras}\label{local}
For a list of $t$ signed indices let $U$ be the tensor product of their unitizations. For $J\subseteq[t]$ let $B_J$ be the summand with positive factors just in $J$, write $\alpha(J)$ for its vector, and let $P_J$ be the kernel of augmenting all factors outside $J$.

\begin{theorem}\label{units}
Over every field extension, the prime ideals of $U$ are exactly the $P_J$. Such an ideal is primitive exactly when $\alpha(J)\in\mathcal S$. Moreover
\[
          J(U)=\Nil(U)=
          \bigoplus_{\substack{K\subseteq[t]\\
                   \text{no }J\supseteq K\text{ has }\alpha(J)\in\mathcal S}} B_K .
\]
Here $\Nil$ is the upper nil radical. All matrices over this ideal are nilpotent after any commutative scalar extension. In particular $U$ is local exactly when no nonempty sublist is allowed.
\end{theorem}
\begin{proof}
Every nonzero prime contains a power of the product of the $t$ ideals imposing positivity in one specified position. It therefore contains one of those ideals. The quotient discards that factor, and induction gives the list, including zero by primeness. An allowed list gives a primitive product of unitizations by the proof above. A nonempty forbidden list has a nonzero nil ideal, the full positive product. Intersecting the primitive kernels gives the formula. Its summands have forbidden vectors. Filter by minimum support size. Multiplication takes unions of supports, so each successive quotient is a finite direct sum of the indicated positive products. Matrix nilpotence follows by taking powers down this finite filtration, also with commutative coefficients. If only the empty list is allowed the radical has quotient the field. Otherwise a nonempty allowed sublist gives another primitive kernel, impossible in a local algebra.
\end{proof}

\section{The complexity of the set of orders}\label{effective}
Take a computable field $F$, with a fixed presentation and algorithms for the field operations and equality. Use an effective index set, either finite or $\N$. By uniformly decidable word problems we mean that equality of finite $F$-linear combinations of words is decidable uniformly in the index. A set is $\Sigma^0_2$ if membership can be written $\exists b\,\forall t\,R(x,b,t)$ with $R$ decidable.

\begin{theorem}\label{computable}
For algebras with uniformly decidable word problems, the possible sets in Theorem~\ref{many} are precisely its $\Sigma^0_2$ sets. The realizations retain all the algebraic conclusions of that theorem. One may retain its growth bounds for every computable nondecreasing unbounded integer function $\omega\ge1$.
\end{theorem}

\begin{proof}
For necessity, vanishing of a finite expression in a tensor product is computably enumerable. On the finite word lists used in each factor, enumerate linear relations, verified by the word problems. Vanishing is witnessed by finitely many of these relations, because the kernel of the tensor of quotient maps is the sum of their separate kernels extended to the other positions. This uses no decision of linear independence over an infinite field. Thus the existence of an element none of whose powers vanishes has the required existential then universal form.

For sufficiency, first approximate $\mathcal S$ by a computable sequence of admissible sets $\mathcal S_h$ so that
\[
           \alpha\in\mathcal S
               \quad\Longleftrightarrow\quad
           \alpha\in\mathcal S_h\ \text{for all sufficiently large }h.
\]
Here admissible means satisfying the closure and field rules of Theorem~\ref{many}. Enumerate all candidate pairs of a vector of size at least two and its existential witness. At time $t$ discard the candidates already refuted by a test through $t$. The closure of any finite list of remaining vectors under the rules is decidable. To decide membership of a given vector, retain only indices in its support, allowing both signs, and work up to its total size. Include the mandatory doubled vectors in the formally real case. All operations preserve size or increase it. The field is fixed, so its field case is a fixed parameter.

For each $b\ge1$ and each of the first $b$ target vectors, issue one event when the target first fails to belong to the closure of the unrefuted candidates among the original positions $1,\ldots,b$. At time $t$ process all $b\le t$, remembering events already issued. Output that closure for the event, and at every time also output the corresponding closure for $b=t$. This gives the sequence, indexed by output number. Only finitely many outputs have bounded $b$. Every true vector has a permanent witness and so is eventually always present. Every false vector is eventually absent for each fixed cutoff, since the surviving true generators cannot imply it. Thus it is omitted at infinitely many events.

Use $\mathcal S_h$ in place of $\mathcal S$ at stage $h$. For a false vector arbitrarily late stages impose all the required nilpotence tests. For a true vector start the witness of Proposition~\ref{witness} after the last omission. This proves the algebraic assertions. The finite searches for tests terminate by Proposition~\ref{induct}. Enumerate the lengths and the finite coefficient arrays by dovetailing, checking the finite polynomial identities over $F$. The conditions on common counts and nonzero sums are decidable.

To recover the word problem insert in each $P$, just before the tag, all ordered pairs of $U$ slots of the preceding level. Use a fixed order on pairs of offsets and multiply both labels by the starting label as in the original list. This preserves the comparison of slots and creates no new $CC$ boundary. Update the background bound using the longer $P$.

For $n\le L_h$ one can now compute $G_{i,n}$ from levels through $h+2$. Indeed a factor from higher up is a linear combination of factors in one level $h+1$ slot or crossing two such slots. A crossing uses only the last and first level $h$ slots, both of type $C$. Every ordered pair of these $C$ labels occurs separately at a join of level $h+1$ slots inside level $h+2$, by the added pairs of $U$ slots. The two $C$ slots there are separate tensor factors. Thus arbitrary contractions of their product occur in the computed span. This proves both inclusions and gives a basis by ordinary elimination.

Finally the growth choice can be made by finite search without effective constants in the arithmetic estimates. Before fixing $L_h$ for $h\ge2$, vary the preceding padding and dovetail the searches for the stage $h$ tests. The count in the growth proof gives a computable bound $K_h n$ for $L_h\le n<L_{h+1}$, independent of the as yet unchosen new padding. For example multiply the number of ordered pairs of new labels by the squared maximum cut rank, and by $100(m+1)(1+a+|P|L_h)$ to bound the placements per unit $n$. Require $K_h L_h\le L_h^{\omega(L_h)}$. Also require the preceding range to meet the lower GK estimate and the level $h$ cut ranks to be at most $L_h$. For fixed previous data the polynomial estimates of Proposition~\ref{induct} guarantee successful trials at all sufficiently large paddings. Every search concerns only one new choice of padding and its following tests. This completes the construction.
\end{proof}

\begin{corollary}\label{hard}
Over every infinite computable field that is not formally real, any $\Sigma^0_2$ set $E\subseteq\{2,3,\ldots\}$ is realized by a single two-generated graded prime just infinite nil algebra $A$ with computable graded multiplication tables, so that
\[
           A\otimes (A^{\opp})^{\otimes n}
               \ \text{is primitive}\quad\Longleftrightarrow\quad n\in E
                  \qquad(n\ge2).
\]
Every other product in this displayed family has all finite matrices nilpotent over arbitrary commutative coefficients. Every positive ordinary power is nil in the same sense.
\end{corollary}
\begin{proof}
Use $0$, the pairs $(1,n),(n,1)$ for $n\in E$, and all pairs with both counts at least two. These form an admissible set. Taking for $E$ the indices of finite computably enumerable sets, shifted by two, gives $\Sigma^0_2$-complete primitivity and $\Pi^0_2$-complete nilness in this fixed family. For completeness, finiteness has the required form by asking for a stage after which no new value occurs. Given $\exists b\,\forall t\,R(n,b,t)$, at stage $s$ enumerate the least $b\le s$ passing all tests through $s$, using $s+1$ if none passes. This enumerates only finitely many values exactly when a permanent witness exists.
\end{proof}

The same construction gives two fixed algebras $A,B$ with $A\otimes B^{\otimes n}$ primitive exactly on $E$, and every power of either algebra separately nil. Use the preceding set of pairs for the two counts after forgetting signs.

For a fixed finite list of algebras over a finite or formally real field, every admissible set is decidable individually. Over a formally real field apply Dickson's lemma in each parity class using addition of doubled vectors. Over a finite field first fix the support, then the residues of the positive coordinates modulo $q-1$. Within each class the possible vectors form an upper set in a finite product of copies of $\N$. This argument does not compute a basis of the upper set from a presentation.

\begin{question}
Can the classification in Theorem~\ref{many} be realized with all factors of GK dimension two?
\end{question}

\end{document}